\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Arithmetic of mathematical implications}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={A Structural Theory of Mathematical Implications: Representation, Classification and Minimal Arithmetic Control},
  pdfkeywords={Finite fields, closure systems, Frobenius, Galois groups, subgroup covers}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb Z_{>0}}
\newcommand{\Aff}{\mathbb A}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\MI}{\operatorname{MI}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Cyc}{\operatorname{Cyc}}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dep}{\mathrm{dep}}
\newcommand{\can}{\mathrm{can}}
\newcommand{\et}{\'etale}
\newcommand{\dow}{\mathord{\downarrow}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{A Structural Theory of Mathematical Implications\\[3pt]
\large Representation, Classification and Minimal Arithmetic Control}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A finite list of predicates induces a closure operator by positive implication.
Which families of operators, one per finite field, arise from a single
algebraic construction? We characterize them by Frobenius data and a
divisibility condition. For a first-order family, it suffices that implications
can only be lost under field extension.
We then minimize the number of geometric points in a finite \'etale
realization outside finitely many characteristics. This minimum is a sum
of weighted subgroup covering costs in the Galois group of the least
field controlling the implications. Requiring the smallest compatible sets of truth patterns
on this group can increase the cost. For two predicates and least control
group $\F_2^r$, the maximum increase is $4^{r-1}-1$ for $r\ge2$.
Finally, we give a finite test for the existence of a least constructible
family of patterns under inclusion at every finite field.
Even when the two costs agree, such a family can fail to exist, as witnessed
by cyclic codes of length seven.
\end{abstract}
\noindent\textbf{Keywords:} Closure systems, finite fields, Frobenius, subgroup covers, cyclic codes.

\noindent\textbf{2020 Mathematics Subject Classification:} 06A15, 12E20, 14G15, 20B05.

\section{Introduction}\label{sec:intro}

Consider three-dimensional subspaces of $K^7$ over a finite field $K$.
Let $P$ mean invariance under cyclic shift and let $Q$ mean containment
of the all-one vector. If $|K|\equiv 6\pmod 7$, some subspaces satisfy
$P$ and every such subspace satisfies $Q$. If $|K|\equiv 3\pmod 7$,
no subspace satisfies $P$. The implication $P\Rightarrow Q$ is true
in both cases. The implication alone cannot tell us whether there is
a witness to its premise.

For this example the splitting of a prime $p\ne 7$ in a quadratic
field determines all positive implications over $\F_p$. Predicting
which truth patterns actually occur requires a Galois extension of degree
six. A third question concerns the smallest set of patterns that suffices
to reproduce the implications. Even if we allow other algebraic objects
with exactly the same implications, no inclusion-minimal choice works
uniformly on all finite fields. Section~\ref{sec:code} proves these claims.

Let $E$ be a fixed finite set of labels. A pattern, also called a
\emph{profile}, is the subset of labels true of one object. For a family
$\Sigma_K\subseteq 2^E$ of profiles, define the implication closure by
\begin{equation}\label{eq:closure}
 c_K(S)=\bigcap_{\substack{A\in\Sigma_K\\ S\subseteq A}}A
 \qquad(S\subseteq E),\qquad \bigcap\varnothing=E.
\end{equation}
A rule $S\Rightarrow i$ holds if $i\in c_K(S)$. Only positive premises
and a single positive conclusion are used. The labels remain fixed. We allow the object
set to be empty, in which case every implication holds. In particular,
$\Sigma_K=\varnothing$ (no object) differs from
$\Sigma_K=\{\varnothing\}$ (objects exist, all predicates false).

The inverse problem starts from the operators $c_K$. A \emph{realization}
may change the objects and the predicates attached to the labels, provided
it induces the specified $c_K$ at every field in question. We distinguish
three quantities throughout.

\begin{center}
\begin{tabular}{@{}p{.26\linewidth}p{.45\linewidth}p{.22\linewidth}@{}}
\toprule
Question & What is minimized & Comparison\\
\midrule
Arithmetic control & A Galois extension predicting the closures
  & Subfield inclusion\\[3pt]
Profiles & Sets of truth patterns realizing the closures
  & Pointwise inclusion\\[3pt]
Degree & Geometric points of a finite \et{} realization
  & Number of points\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Classification.}
Each witness to the failure of an implication persists under field extension
if all predicates are constructible. Thus $c_{K'}\le c_K$
when $K\subseteq K'$, where the order is pointwise inclusion.
Theorem~\ref{thm:allfields} proves a converse for families defined by
first-order formulas. Our construction uses a finite \et{} scheme
outside finitely many characteristics and smooth affine curves in the
exceptional characteristics. Theorem~\ref{thm:tower} gives the precise
condition on any one tower of extensions.

\paragraph{Minimum degree.}
Fix the least Galois extension predicting the closures outside finitely
many characteristics. For each profile $A$ the implications force $A$
on certain cyclic subgroup classes and allow it on a possibly larger set.
Theorem~\ref{thm:cover} computes the least number $d$ of geometric points
by optimizing a weighted cover between these two sets. Demanding the
least compatible profile table on this group gives a second cost
$d_{\can}$. For example, with two labels and group $\F_2^4$, one can
have $d=11$ and $d_{\can}=74$. Theorem~\ref{thm:gap} determines the sharp
additive gap and the asymptotic maximum ratio for $\F_2^r$.

\paragraph{Least profiles.}
A table on a fixed group is less flexible than a table indexed by the
actual fields. For the latter, one can modify a construction at
any specified finite set of primes. Theorems~\ref{thm:holes}
and~\ref{thm:globalleast} give the exact test for a least table in this
order. Failure of the test rules out even a minimal table. A least table
forces $d=d_{\can}$, but equality does not suffice
(Corollary~\ref{cor:comparison} and Section~\ref{sec:code}).

\paragraph{Relation to earlier work.}
Implications of binary contexts and intersection generation are classical
in formal concept analysis and Horn logic
\cite{GW,KKS}. Implications varying with conditions are studied in triadic
contexts \cite{GO}. Our environments come with field inclusions and, away
from exceptional primes, with Frobenius power maps. We use the standard
isotone extension bounds into complete lattices \cite{Dov}.

Ax \cite{Ax} supplies the arithmetic description of individual sentences.
The gcd classes on a fixed tower are the full Frobenius progressions of
Fried \cite[\S1.3.3]{Fried}. Galois stratification treats more general
definable sets \cite{FS,FHJ}. Van den Dries \cite[(3.4)]{vdD} reduces
existential formulas over sufficiently large finite fields to conjunctions
of univariate root tests with parameters
\cite[Theorem~6.5]{FHJ}. For polynomial systems over prime fields,
J\"arviniemi \cite{Jar} gives a single univariate test valid at every prime.
Our realization problem asks for one labelled construction on all finite
fields, including every extension degree in each exceptional characteristic.

Serre's theory of Frobenian functions \cite[\S3.3]{Serre} supplies the
least Galois field and density rigidity. We make explicit why the
order on cyclic subgroups survives passage to this field and how prime
fields control all extension degrees.

Kronecker equivalence relates agreement of root-existence tests away
from finitely many primes to unions of conjugate subgroups
\cite{Jehne,Praeger,FHS}. This includes a common Galois closure
for the inclusion-minimal fields in a Kronecker class
\cite[pp.~21--22]{Praeger}. In our setting a finite \et{} algebra can have
several factors, each carrying its own profile. Each profile has a
required support and an allowed support. We minimize the sum of the
orbit sizes subject to both constraints.

\section{Profiles required by a closure}\label{sec:profiles}

Write $\Cl(E)$ for the lattice of extensive, monotone, idempotent maps on
$2^E$, ordered pointwise by inclusion. Put
$\Fix(c)=\{A\subseteq E:c(A)=A\}$. These closed sets are closed under
intersections, including the empty intersection. The order on operators is
the reverse of inclusion of their closed-set families. Let $\MI(c)$ consist
of the \emph{proper} meet-irreducible closed sets. Thus $A\ne E$ and
$A=B\cap C$ with $B,C$ closed implies $A=B$ or $A=C$.

We record the classical generation criterion for finite closure systems
\cite[\S5]{Ganter}. Under the convention in \eqref{eq:closure} the top
element needs no generator.
\begin{lemma}\label{lem:interval}
The profile families inducing $c$ are exactly those in the interval
\[
                   \MI(c)\subseteq\Sigma\subseteq\Fix(c).
\]
\end{lemma}
\begin{proof}
The closed sets of \eqref{eq:closure} are precisely the intersections of
members of $\Sigma$. Each proper meet-irreducible must occur in any such
generating family, by induction on the number of factors. Conversely, whenever
a proper closed set is reducible, express it as an intersection of two strictly
larger closed sets. The process terminates by finiteness and expresses every
closed set as an intersection of members of $\MI(c)$.
\end{proof}

For example, the identity closure on $\{a,b\}$ is generated by
$\{\{a\},\{b\}\}$. Adding $\varnothing$ or $\{a,b\}$ changes the
realized profiles while preserving every positive implication.

\begin{proposition}[Compatible profiles]\label{prop:min}
Let $e\mapsto c_e$ be isotone from a poset $I$ to $\Cl(E)$. Require
$\Sigma_f\subseteq\Sigma_e$ for $e\le f$. The least family inducing
the $c_e$ is
\begin{equation}\label{eq:abstract}
                    \Sigma_e^*=\bigcup_{f\ge e}\MI(c_f).
\end{equation}
Every nested family between $\Sigma_e^*$ and $\Fix(c_e)$ works.
\end{proposition}
\begin{proof}
Nesting forces each indicated inclusion by Lemma~\ref{lem:interval}.
For $e\le f$, every $c_f$-closed set is $c_e$-closed. Thus the displayed
family is nested, contains $\MI(c_e)$ and stays inside $\Fix(c_e)$.
\end{proof}

The following interpolation statement is the closure-lattice instance of
the complete lattice extension principle \cite{Dov}.
\begin{proposition}[Partial observations]\label{prop:partial}
Given $d_o\in\Cl(E)$ for $o\in O\subseteq I$, an isotone completion
exists exactly when the given values respect the order on $O$.
When this condition holds, the possible values at any specified $e\in I$
form the entire interval
\begin{equation}\label{eq:bounds}
  \left[\ \bigvee_{o\in O,\,o\le e}d_o,\quad
              \bigwedge_{o\in O,\,e\le o}d_o\ \right].
\end{equation}
\end{proposition}
\begin{proof}
Necessity is immediate. For compatible data each endpoint, as a function
of $e$, is an isotone completion. A value
between them can be prescribed at $e$ without breaking order compatibility,
after which the lower endpoint construction extends the enlarged data.
The empty join is the identity and the empty meet takes the
constant value $E$.
\end{proof}

\section{One finite-field tower}\label{sec:tower}

A constructible system over a base $R$ consists of a finite-type $R$-scheme
$X$ and constructible subsets $P_i\subseteq X$, $i\in E$. At a field-valued
point, membership refers to its image in $X$. Thus field extension preserves
the exact profile. For a fixed prime power $q$, abbreviate
$\Sigma_{\F_{q^m}}$ and $c_{\F_{q^m}}$ to $\Sigma_m$ and $c_m$.
If $m\mid n$ then $\Sigma_m\subseteq\Sigma_n$ and $c_n\le c_m$.

\begin{lemma}[Existence spectra]\label{lem:spectra}
A set $U\subseteq\N$ occurs as the set of extension degrees at which a
constructible set over $\F_q$ has a point if and only if it is upward closed
under divisibility and, for some $M,L\in\N$, membership for $m>M$ depends
only on $\gcd(m,L)$. Equivalently, $U$ is upward closed and has the form
\begin{equation}\label{eq:spectrum}
                 U=\left(\bigcup_{d\in D}d\N\right)\setminus B
\end{equation}
with $D$ a finite divisibility antichain and $B$ a finite subset of the union.
It can be realized by a finite disjoint union of smooth affine curves,
allowing the empty union.
\end{lemma}
\begin{proof}
First take a disjoint locally closed partition over $\F_q$ subordinate
to a finite affine cover. On each part pass to $\overline{\F}_q$ and
partition the constructible set into finitely many
disjoint geometrically irreducible locally closed pieces permuted by
Frobenius. One construction takes the irreducible components of the closure
with reduced structure, deletes pairwise intersections, and in each remaining
component takes the interior of the given set. These interiors are dense
by constructibility. The leftover set has smaller dimension, so induction
applies. At every stage the pieces can be chosen by this same rule
on all components, so Frobenius permutes them.

An $\F_{q^m}$-point must lie in a piece fixed by the $m$th power of
Frobenius, since a geometric point belongs to just one piece.
For a piece of orbit length $d$, its reduced closure and the reduced
closed complement in that closure are stable under the $d$th power.
Both therefore descend to $\F_{q^d}$. The resulting geometrically
irreducible locally closed variety, by Lang--Weil
\cite{LW}, has a point over every sufficiently large extension of that
field. For a zero-dimensional piece this is immediate. Therefore, apart
from a finite initial segment, membership is a union of divisibility
conditions. Upward closure follows by extension of points.

Conversely, suppose that an upward set has the indicated eventual gcd
description. Its positive gcd classes are upward among divisors of $L$.
Indeed one may multiply arbitrarily large representatives of class $g$
by $h/g$ for $g\mid h\mid L$ to reach class $h$. Any $m\in U$ has a
positive gcd class, by multiplication by arbitrarily large integers
coprime to $L$. Taking the minimal positive classes as $D$ proves
\eqref{eq:spectrum}. Conversely that form gives eventual gcd dependence.

For each $d\in D$ take $\Aff^1_{\F_{q^d}}$ viewed over $\F_q$.
For every $b\in B$ divisible by $d$ delete all closed points with degree
over $\F_{q^d}$ dividing $b/d$. There are finitely many such points.
The resulting open affine curve contributes no point at a forbidden degree.
For $d\nmid m$ there is no embedding $\F_{q^d}\hookrightarrow\F_{q^m}$.
If $d\mid m$ and $m\in U$, a closed point of exact degree $m/d$ exists
on the line, by existence of irreducible polynomials of every positive
degree over a finite field. It survives, since deletion would give
$m\mid b$ for some $b\notin U$. The union of these curves realizes $U$.
\end{proof}

\begin{theorem}[Classification on one tower]\label{thm:tower}
A sequence $(c_m)_{m\ge1}$ in $\Cl(E)$ is constructibly realizable
over $\F_q$ if and only if
\begin{enumerate}
\item $c_n\le c_m$ whenever $m\mid n$,
\item $c_m$ depends only on $\gcd(m,L)$ for $m>M$, for some $M,L\in\N$.
\end{enumerate}
One can take smooth affine curves and clopen predicates.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:spectra} to each of the finitely many exact-profile
loci. A common cutoff and a common multiple of their periods work.
Conversely, for each $A\subseteq E$ the set
$\{m:c_m(A)=A\}$ is upward closed and has the required eventual form.
Realize it by curves labelled constantly by $A$. The disjoint union
realizes $\Sigma_m=\Fix(c_m)$, which suffices by Lemma~\ref{lem:interval}.
\end{proof}

In particular, the failure degrees of one rule have the form
\eqref{eq:spectrum}, by applying the lemma to its counterexamples.
The finite exceptions are essential. The open curve obtained from
$\Aff^1_{\F_q}$ by deleting all $\F_q$-points has points exactly for $m>1$.
A Boolean combination of finitely many univariate root tests over $\F_q$
cannot have this spectrum. At every sufficiently large prime degree the
tests have their degree-one values, as seen from the degrees of their
irreducible factors. For example, $\exists x\,(x^2\ne x)$ separates
$\F_2$ from all its proper finite extensions. No finite Boolean
combination of univariate polynomial root tests with integer
coefficients makes that distinction.

\section{Classification over all finite fields}\label{sec:global}

For a finite group $G$, write $\Cyc(G)$ for the poset of conjugacy classes
of cyclic subgroups, ordered by subconjugacy. We use $[C]$ for a class
and $C\preceq J$ to mean that $C$ is contained in a conjugate of $J$.
Fix an algebraic closure of $\Q$. At an unramified prime $p$ of a finite
Galois extension $L/\Q$, let $g_p$ represent the arithmetic Frobenius
conjugacy class in $G=\Gal(L/\Q)$. Set
\[
             \xi_L(p,m)=[\langle g_p^m\rangle].
\]
The choice of representative is immaterial. We call a statement about
these pairs \emph{generic} if one finite set of primes can be excluded
and the statement then holds for \emph{all} $m\ge1$.

\subsection{Arithmetic data for sentences}

In a first-order system the objects are tuples satisfying a fixed formula
$\alpha(x)$, and the labels are fixed formulas $\beta_i(x)$ in the ring
language with integer coefficients. All quantifiers range over the given
field. Each exact profile $A$ is detected by the sentence
\[
  \exists x\left(\alpha(x)\land\bigwedge_{i\in A}\beta_i(x)
             \land\bigwedge_{i\notin A}\neg\beta_i(x)\right).
\]
A constructible system over $\Z$ has first-order profile tests. On
a finite affine cover, each such test is a finite disjunction of
existential conditions on the coordinates.

\begin{definition}\label{def:data}
An arithmetic description of a family $c_{p,m}=c_{\F_{p^m}}$ consists of
a finite Galois extension $L/\Q$, a finite set $B$ of primes containing
the ramified primes, a map $\Phi:\Cyc(G)\to\Cl(E)$, and for each
$p\in B$ finite tower data, as follows.
\begin{align}
 c_{p,m}&=\Phi(\xi_L(p,m)) &&(p\notin B,\ m\ge1),\label{eq:horizontal}\\
 c_{p,m}&=\psi_p(\gcd(m,L_p)) &&(p\in B,\ m>M_p).\label{eq:vertical}
\end{align}
Here $M_p,L_p\in\N$, the domain of $\psi_p$ is the set of divisors of
$L_p$, and $c_{p,1},\ldots,c_{p,M_p}$ are specified separately.
The same terminology applies with profile families or truth values as targets.
\end{definition}

\begin{proposition}[First-order data]\label{prop:ax}
A family of closures on $E$ is first-order realizable on all finite fields
if and only if it has an arithmetic description. The same equivalence
holds for exact profile families. No order condition is imposed on the data.
\end{proposition}
\begin{proof}
For necessity apply Ax's reduction \cite[Theorems~11, 11$'$ and~12]{Ax} to
the finitely many profile sentences. Apart from finitely many field
sizes each sentence is a Boolean combination of tests for roots of
univariate integer polynomials. Take a common splitting field of the
nonconstant square-free parts in characteristic zero. Outside finitely
many primes (including those where the leading coefficients vanish
or distinct roots coalesce), a root exists over $\F_{p^m}$ exactly when $g_p^m$ fixes
a root. This depends only on $\xi_L(p,m)$. Enlarge $B$ to contain
the characteristics of all exceptional field sizes. At a fixed prime,
a nonconstant reduction has a root exactly on the multiples of the degrees
of its irreducible factors. Constant reductions give constant tests.
Taking least common multiples and retaining the finitely many exceptions
gives \eqref{eq:vertical}. Apply \eqref{eq:closure} to obtain the closure data.

For sufficiency, first work away from $B$. Put $b=\prod_{p\in B}p$. For $J\le G$ the scheme
$\Spec\mathcal O_{L^J}[1/b]$ is finite \et{} over $\Z[1/b]$.
Its geometric generic fibre is the $G$-set $G/J$. Its points over
$\F_{p^m}$ for $p\notin B$ are the fixed points of $g_p^m$ on $G/J$,
by the finite \et{} correspondence and the decomposition of unramified
primes \cite{Stacks,Serre}. Thus the test for existence of a point is
exactly $ \langle g_p^m\rangle\preceq J$. Using a finite presentation
of the algebra gives a ring sentence. Taking $J$ cyclic supplies all
principal lower sets, whose Boolean combinations separate all classes.

At each $p\in B$, test the characteristic by $p\cdot1=0$ and divisibility
$d\mid m$ by a root test for an irreducible polynomial of degree $d$
over $\F_p$. Finite cardinality tests isolate the initial segment.
This yields a sentence for the occurrence of each desired profile.
Use a tuple of bits indexed by $E$ and accept a bit vector precisely when
the sentence for its support holds. Taking its coordinate tests gives the
specified profiles. For prescribed closures use their closed sets as
the desired profiles.
\end{proof}

\Needspace{14\baselineskip}
\subsection{Order and the converse construction}

\begin{theorem}[Simultaneous realization]\label{thm:allfields}
For a family of closures $c_{p,m}$ on $E$, the following are equivalent.
\begin{enumerate}
\item One constructible system over $\Z$ realizes the family on all finite fields.
\item The family is first-order realizable and
\begin{equation}\label{eq:mon}
            m\mid n\quad\Longrightarrow\quad c_{p,n}\le c_{p,m}
                 \qquad\text{for every prime }p.
\end{equation}
\item It has an arithmetic description with $\Phi$ isotone and
\eqref{eq:mon} on each exceptional tower, including its initial segment.
\end{enumerate}
One can realize the data by a finite \et{} scheme over the complementary
open base and a finite union of smooth affine curves over the exceptional
prime fields, with clopen labels throughout.
\end{theorem}
\begin{proof}
Extension of points and the first-order profile tests give (1) $\Rightarrow$
(2). To see (2) $\Rightarrow$ (3), take the description of
Proposition~\ref{prop:ax}. If $C\le J$ are cyclic, Chebotarev supplies
a prime outside $B$ with Frobenius conjugate to a generator of $J$.
Raising it to the power $[J:C]$ gives a generator of the corresponding
conjugate of $C$. By \eqref{eq:mon}, $\Phi([C])\le\Phi([J])$.

For (3) $\Rightarrow$ (1), put $b=\prod_{p\in B}p$. On $\Cyc(G)$ choose
any reverse-nested profile family between the two bounds of
Proposition~\ref{prop:min}.
For each $A\subseteq E$ its support is a lower set. For every maximal
class $[J]$ of that set take a copy of $\Spec\mathcal O_{L^J}[1/b]$
labelled by $A$. The fixed-point test in Proposition~\ref{prop:ax}
gives exactly the chosen profiles. At $p\in B$ use
Theorem~\ref{thm:tower}, viewing its curves as schemes over $\Z$ supported
at $p$. The disjoint union realizes all the data. In particular, this
construction permits the exceptional towers to be prescribed independently.
\end{proof}

\begin{corollary}[Profiles and sentences]\label{cor:preservation}
A first-order profile family has a constructible realization on all finite
fields exactly when $\Sigma_{p,m}\subseteq\Sigma_{p,n}$ for $m\mid n$.
A ring sentence with integer coefficients is equivalent on all finite fields
to an existential sentence with quantifier-free matrix exactly when its truth
is preserved under finite-field extensions.
\end{corollary}
\begin{proof}
Assume the stated inclusions. For each profile, its occurrence sentence
has a lower set of cyclic
classes by the power argument in Theorem~\ref{thm:allfields}. Its
exceptional spectra are upward closed and have eventual gcd descriptions
by Proposition~\ref{prop:ax}. Apply Lemma~\ref{lem:spectra} to those
spectra and take the labelled disjoint union as before. For one
extension-preserved sentence use its truth set as the support of a single
profile with no labels. The schemes used here are affine over $\Z$, including the
punctured affine lines, and a finite disjoint union of affine schemes
is affine. A finite presentation of its coordinate algebra therefore
gives the desired existential sentence on every finite field. The
converses follow by retaining the same points or witnesses under extension.
\end{proof}

The two criteria concern different data. In Theorem~\ref{thm:allfields}
the representing objects may have different profiles from the original
ones. Corollary~\ref{cor:preservation} preserves profiles, without requiring
an identification of the original objects.

\section{The least field of control}\label{sec:least}

A finite Galois extension \emph{controls} a family if it gives
\eqref{eq:horizontal} generically. Fix a family with such a description.
The following is the least-field construction for Frobenian functions
\cite[Propositions~3.7--3.9 and the notation after Proposition~3.7]{Serre}, applied to closures, with
the order and extension-degree assertions made explicit.

\Needspace{10\baselineskip}
\begin{proposition}[Descent and rigidity]\label{prop:least}
There is a unique least controlling extension $L_{\dep}/\Q$, contained in
every controlling extension. For a given description put
\begin{equation}\label{eq:stab}
 f(g)=\Phi([\langle g\rangle]),\qquad
 N_f=\{u\in G:f(gu)=f(g)\ \text{for all }g\in G\}.
\end{equation}
Then $L_{\dep}=L^{N_f}$. Isotonicity, when present, survives descent.
Two families admitting controlling fields and agreeing on a density-one set
of prime fields agree generically at all extension degrees. The least-field and rigidity assertions also
apply to exact profile tables.
\end{proposition}
\begin{proof}
The right translation stabilizer $N_f$ is a subgroup, normal because $f$
is a class function. It is the largest normal subgroup through whose quotient
$f$ factors. Let $\bar g$ denote the image of $g$ in $G/N_f$.
If $\bar g^a$ generates $\langle\bar g\rangle$, choose
$b\equiv a\bmod\ord(\bar g)$ coprime to $\ord(g)$. Indeed, at the primes
dividing $\ord(g)$ but not $\ord(\bar g)$ one may prescribe $b\equiv1$.
Then $f(g^b)=f(g)$, so the descended value is independent of the chosen
generator. It is invariant under conjugacy, and, for isotone $\Phi$,
$f(g^j)\le f(g)$ for every $j$. This proves the required order relation
on the quotient. Taking powers commutes with projection.

Pull any two descriptions back to the Galois group of their compositum.
By Chebotarev, agreement on a density-one set of primes forces equality
on every conjugacy class. The stabilizer of a pullback along a surjection
is the inverse image of the original stabilizer. The common function
therefore gives the same fixed field for both descriptions. This proves
leastness and uniqueness, and equality on powers gives rigidity.
\end{proof}

For example, any given finite Galois extension $L/\Q$ occurs as the least
field for one label. Take $\Spec\Q\sqcup\Spec L$, with the label true
on the first summand alone, and extend over the unramified base. The rule
with empty premise fails precisely at the identity Frobenius class, whose
right translation stabilizer is trivial.

\begin{corollary}[Determination by prescribed observations]\label{cor:queries}
Fix $L$, a known exceptional set $B$ containing its ramified primes, and
$E\ne\varnothing$. Allow all isotone maps $\Phi$ in \eqref{eq:horizontal}
with this controlling field, without requiring it to be least. Among fixed
lists of good primes the minimum number whose prime-field closures determine
$\Phi$ universally is $|\Cyc(G)|$. If every prime in the list supplies its
whole extension tower, the minimum is $|\max\Cyc(G)|$.
\end{corollary}
\begin{proof}
Every cyclic class can be sampled by Chebotarev. A tower covers its
entire principal lower set. Conversely, for any class $e$ choose
$c_0<c_1$ in $\Cl(E)$. Two isotone maps take the larger value on
$\uparrow e$ and on $(\uparrow e)\setminus\{e\}$ respectively, and the
smaller value elsewhere. Both are realizable by
Theorem~\ref{thm:allfields}. They differ only at $e$. In the tower
experiment a maximal class cannot be reached from another class.
\end{proof}
For partial observations of these classes,
\eqref{eq:bounds} consequently gives the exact range at any unobserved
class. The argument fixes the observations in advance.

\section{Minimum degree of a finite \et{} realization}\label{sec:cover}

We now fix a constructibly realizable closure family and work generically. Use the
least controlling field $L=L_{\dep}$, with table $\Phi$. We call $G=\Gal(L/\Q)$ the \emph{least control group},
where leastness refers to inclusion of the fields.
The degree of a finite \et{} realization with clopen labels is the cardinality
of its geometric generic fibre. We permit any splitting field and
require equality of closures at every extension degree outside finitely
many characteristics. By the finite \et{} correspondence \cite{Stacks}, the geometric
points form a finite Galois set. The splitting field is the fixed field
of the kernel of this action. It is $\Q$ for the empty set. A clopen
label is constant on each orbit. The degree counts all the points,
even when several orbits carry the same profile.

\paragraph{Required and allowed supports.}

For $A\subseteq E$ define the lower sets
\begin{align}
 R_A&=\dow\{u\in\Cyc(G):A\in\MI(\Phi(u))\},\label{eq:req}\\
 D_A&=\{u\in\Cyc(G):A\in\Fix(\Phi(u))\}.\label{eq:allow}
\end{align}
Here $\dow X$ consists of the elements below some member of $X$.
By Proposition~\ref{prop:min}, $R_A\subseteq D_A$, and the least compatible
profile table on this poset is
\[
                     \Sigma^{\can}(u)=\{A:u\in R_A\}.
\]
We call this table canonical relative to the least controlling field.
It has the same least field as the closures, since it determines them
and is defined on $G$. Section~\ref{sec:exact} explains why leastness
on this poset differs from leastness at each individual field.

To see the role of a subgroup $J\le G$, note that a coset $xJ$ is
fixed by $C$ exactly when $x^{-1}Cx\le J$. Thus the orbit $G/J$
costs $[G:J]$ points and supplies a single profile on
$T(J)=\{[C]\in\Cyc(G): C\preceq J\}$. For lower sets $R\subseteq D$
put
\begin{equation}\label{eq:weight}
 w_G(R,D)=\min_{\mathcal J}
     \left\{\sum_{J\in\mathcal J}[G:J]\ \middle|\
        R\subseteq\bigcup_{J\in\mathcal J}T(J)\subseteq D\right\}.
\end{equation}
The minimum ranges over sets of representatives of subgroup classes,
allowing the empty set. To obtain a feasible cover take cyclic representatives
of the maximal elements of $R$. It suffices to cover these maximal elements
and to use subgroups maximal among those with $T(J)\subseteq D$.
Indeed enlarging an admissible subgroup within this constraint retains
coverage and decreases its index.

\begin{theorem}[Degree and splitting field]\label{thm:cover}
Let $d$ be the minimum degree for the closures and $d_{\can}$ the minimum
degree for the exact profiles $\Sigma^{\can}(\xi_L(p,m))$ generically. Then
\begin{equation}\label{eq:cost}
 \boxed{\quad d=\sum_{A\subseteq E} w_G(R_A,D_A),\qquad
 d_{\can}=\sum_{A\subseteq E} w_G(R_A,R_A).\quad}
\end{equation}
In both problems the comparison is generic, allowing the exclusion of
finitely many characteristics. Every minimizing realization has splitting field exactly
$L$. A realization with strictly larger splitting field admits a strict
degree reduction.
\end{theorem}
\begin{proof}
First suppose the action factors through $G$. The set of cyclic classes
where $A$ occurs is the union of $T(J)$ over its orbits. The set must
contain $R_A$ by nesting, and it must lie in $D_A$ by closedness.
Conversely, any simultaneous choice of such unions induces $\Phi$
by Lemma~\ref{lem:interval}. Orbits carry a single profile, so the
minimizations are independent. Each selected orbit is realized by
$\Spec L^J$ with the indicated labels. Requiring the canonical table
fixes the upper support at $R_A$.

\smallskip
\noindent\emph{Descent of an arbitrary realization.}
Let $K$ be the actual splitting field of an arbitrary realization.
It controls the closure family, so $L\subseteq K$.
Write $\Gamma=\Gal(K/\Q)$ and $\pi:\Gamma\twoheadrightarrow G$.
By Chebotarev the closures at \emph{every} cyclic subgroup $W$ of
$\Gamma$ are $\Phi([\pi(W)])$. For the exact problem the corresponding
profiles are $\Sigma^{\can}([\pi(W)])$. Replace each orbit $\Gamma/U$
of profile $A$ by $G/\pi(U)$ with the same profile.

To verify the upper bound on the support, any cyclic subgroup of $\pi(U)$
has a generator lifting into $U$. The cyclic group generated by that lift
fixes a point of $\Gamma/U$, so its image is allowed for $A$. Conjugation
gives the assertion on all of $T(\pi(U))$, using $R_A$ as the allowed
set in the exact problem. To verify coverage, at any class requiring $A$
by meet-irreducibility, lift a generator. Some orbit of profile $A$ has a
point fixed by that lift. If this point is $xU$, then $\pi(x)\pi(U)$ is fixed by the
original generator. The projected orbit therefore covers the given class.
Downward closure supplies all of $R_A$.

The new orbit size is $[G:\pi(U)]=[\Gamma:U\ker\pi]\le[\Gamma:U]$.
If $\ker\pi\ne1$, at least one inequality is strict, since otherwise
the normal subgroup $\ker\pi$ would fix every geometric point, contradicting
the definition of $K$. The new splitting field is contained in $L$ and controls the
closures. It must equal $L$.
\end{proof}

For one label the only proper profile is $\varnothing$. Whenever it is
closed it is meet-irreducible, so its two supports agree. The formula then
reduces to covering a fixed root-existence set by conjugates of subgroups.
Already with two labels the intermediate choice between $R_A$ and $D_A$
can substantially reduce the degree.

\Needspace{13\baselineskip}
\section{The sharp two-label penalty}\label{sec:gap}

Let $G=\F_2^r$, $r\ge2$, and $N=2^r$. We identify $\Cyc(G)$ with $G$,
with $0$ below every nonzero vector and the latter mutually incomparable.
In this notation $T(J)=J$ for each subspace $J$. Every nonempty lower
set contains $0$. Such groups are realized over $\Q$ by adjoining square
roots of $r$ distinct primes, whose square classes are independent.

\begin{lemma}\label{lem:pairs}
For any lower set $R$ one has $w_G(R,R)\le N^2/4$.
For $r>2$ equality holds precisely when
$R=\{0\}\cup S$ for an affine hyperplane $S$ missing $0$.
For $r=2$ the equality cases are these sets and $\{0\}$.
\end{lemma}
\begin{proof}
The empty set costs zero, and $\{0\}$ costs $N$. Otherwise choose
$v\in R\setminus\{0\}$ and partition $G$ into pairs $\{x,x+v\}$.
The pair $\{0,v\}$ is covered by its line at cost $N/2$. For any other
pair, pay nothing if it misses $R$, use a line of cost $N/2$ for a
singleton, and use $\langle v,x\rangle$ of cost $N/4$ for a full pair.
The plane in the last case is contained in $R$. There are $N/2$ pairs.

If equality holds, every other pair contains exactly one point of $R$,
for each choice of $v$. Thus $S=R\setminus\{0\}$ has size $N/2$ and
$v+S=G\setminus S$ for every $v\in S$. For fixed $v\in S$, each element
$v+w$ with $w\in S$ stabilizes $S$ by translation. The stabilizer is
proper and contains $v+S$, so is an index-two subgroup and $S$ is its
other coset. Conversely, the sum of two distinct points of that coset is
a nonzero point outside $R$. A subspace in $R$ covers at most one point
of $S$, forcing $N/2$ lines of cost $N/2$ each.
\end{proof}

\begin{theorem}[Two labels]\label{thm:gap}
Among constructibly realizable closure tables on two labels with least
control group $\F_2^r$,
$r\ge2$, one has
\[
 \max(d_{\can}-d)=4^{r-1}-1,\qquad
 \max\frac{d_{\can}}{d}\ \sim\ \frac{4^{r-1}}{2r}
                      \quad(r\longrightarrow\infty).
\]
Here $G=\F_2^r$ is written additively. For each $r$ a single example gives
$d_{\can}=4^{r-1}+2r+2$ and $d=2r+3$.
\end{theorem}
\begin{proof}
The full label set is never required. Each singleton, whenever closed,
is meet-irreducible. Only the empty profile can contribute a difference.
If its required support is nonempty, its cost is at least one in either
problem. Lemma~\ref{lem:pairs} proves the upper bound for the difference.
For the ratio we use the classical lower bound $2r$ for faithful
permutation actions of $\F_2^r$ \cite[p.~408]{Franchi}. We include
the short proof. A minimum realization is faithful on $G$ by
Theorem~\ref{thm:cover}.
The stabilizers of its orbits intersect trivially since $G$ is abelian.
Their codimensions $c_i$ sum to at least $r$, so
$d=\sum_i 2^{c_i}\ge2\sum_i c_i\ge2r$.

Take $E=\{a,b\}$, let $S$ be an affine hyperplane missing $0$, and
choose $h\in S$. Prescribe the following closed sets, writing $a,b$
for their singleton sets in the table.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Class $x$ & Closed sets & Proper meet-irreducibles\\
\midrule
$x\notin S$ & $\varnothing,a,b,E$ & $a,b$\\
$x\in S\setminus\{h\}$ & $\varnothing,a,E$ & $\varnothing,a$\\
$x=h$ & $\varnothing,E$ & $\varnothing$\\
\bottomrule
\end{tabular}
\end{center}
The closure at $0$ is the identity, giving isotonicity.
The last row occurs at just one vector, so the translation stabilizer
is trivial. Theorem~\ref{thm:allfields} and Proposition~\ref{prop:least}
give the desired least control group.

For $\varnothing$ the required support is $\{0\}\cup S$ while the allowed
support is all of $G$. The costs are $N^2/4$ and $1$, respectively.
For $b$ the support is the linear hyperplane $G\setminus S$, of cost two.
For $a$ the support is $G\setminus\{h\}$. Any covering subspaces $J_i$
avoiding $h$ have trivial intersection, because the whole coset
$h+\bigcap_i J_i$ is missed. The codimension argument gives cost at least
$2r$. Choose coordinates with $h=(1,\ldots,1)$. The $r$ coordinate
hyperplanes cover precisely $G\setminus\{h\}$ and attain that cost.
Summation proves the claimed degrees. The example and the upper bound
$1+(4^{r-1}-1)/(2r)$ for the ratio give the asymptotic.
\end{proof}

For $r=2,3,4$ the pairs $(d_{\can},d)$ in the construction are
$(10,7)$, $(24,9)$ and $(74,11)$. The saving comes entirely from adding
one logically dispensable profile at some cyclic classes. This replaces
many orbits with stabilizers of order two by a single fixed point.

\Needspace{9\baselineskip}
The following bound applies to all finite control groups.

\begin{proposition}\label{prop:universal}
For a least control group of order $N\ge4$ and two labels,
\[
                        d_{\can}-d\le N^2/4-1 .
\]
For $N>4$, equality requires an elementary abelian $2$-group.
\end{proposition}
\begin{proof}
It suffices to bound $w_G(R,R)$ for one lower set, as in
Theorem~\ref{thm:gap}. The empty set and the identity class alone cost
$0$ and $N$. Otherwise put $I=\{x\in G:x^2=1\}$.
For every required cyclic class of order at least three, use its cyclic
representative as a stabilizer. Its index is at most $N/3$, and at least
two elements outside $I$ generate its representative. These generators
are disjoint across classes, so this costs at most $N|G\setminus I|/6$.

If no required involution is central, each required involution class has
at least two elements. Using one cyclic representative per such class
costs at most $N(|I|-1)/4$. Otherwise fix a required central involution
$v$. Partition $I$ into pairs $\{x,xv\}$, using the order-two subgroup
of $v$ for the first pair. Each remaining pair costs at most $N/2$,
as in Lemma~\ref{lem:pairs}, because $x$ and $v$ commute and the four-group
is admissible when both elements are required. Thus the cost on $I$ is
at most $N|I|/4$. Adding the two bounds proves the assertion.
For equality with $N>4$ one needs $I=G$, which forces the group to be
abelian of exponent two.
\end{proof}

\section{Least profiles on actual finite fields}\label{sec:exact}

We now compare profile families by inclusion at \emph{each} field.
A realization may replace the original objects and predicates while
keeping the prescribed closure at every field. The order is on the tables
of profiles, so two realizations with identical tables are identified.
A least table is contained in every table. A minimal table has no strictly
smaller table in this order.

For a realizable closure family define its lower bound
\begin{equation}\label{eq:envelope}
                 \Lambda_{p,m}=\bigcup_{d\mid m}\MI(c_{p,d}).
\end{equation}
Every constructible realization contains $\Lambda_{p,m}$ by
Proposition~\ref{prop:min} with the divisibility order reversed.
For $p\notin B$ and $L=L_{\dep}$ we have
\[
   \Lambda_{p,m}\subseteq\Sigma^{\can}(\xi_L(p,m)).
\]
Indeed, the left side uses only the overgroups obtained from $g_p^d$
with $d\mid m$, whereas the right side uses all cyclic overgroups up to
conjugacy. The issue is whether the locally forced profiles can occur
\emph{simultaneously and alone}. We first give a complete test on one tower.

\subsection{One tower and its finite test}

Fix a constructibly realizable tower as in Theorem~\ref{thm:tower}.
The input to the test consists of a cutoff $M\ge1$, an integer modulus
$L\ge1$, the closures through $M$ and the table $\psi$ such that
$c_m=\psi(\gcd(m,L))$ for $m>M$. Here $L$ denotes a period parameter.
For one profile $A$ define
\begin{align*}
 S&=\{s\in\N:s\le M,\ A\in\MI(c_s)\},\\
 T&=\{t\in\N:t\mid L,\ A\in\MI(\psi(t))\},\\
 U&=\{m\in\N:\exists d\mid m,\ A\in\MI(c_d)\},\qquad
 V=\bigcup_{s\in S\cup T}s\N .
\end{align*}
Thus $U$ is the support of $A$ in the lower bound
\eqref{eq:envelope}. We have $U\subseteq V$. Each element of $V\setminus U$
is called a hole. For a prime $\ell\mid L$ put
\[
 b_\ell=\max\{v_\ell(L),\,1+\lfloor\log_\ell M\rfloor\}.
\]

\Needspace{15\baselineskip}
\begin{theorem}[Test on one tower]\label{thm:holes}
For a constructibly realizable tower with the data just specified,
the following conditions are equivalent for each profile $A$.
\begin{enumerate}
\item $U$ is a constructible existence spectrum over $\F_q$.
\item $V\setminus U$ is finite.
\item For each $t\in T$ and prime $\ell\mid L$,
\begin{equation}\label{eq:probe}
                      \lcm(t,\ell^{b_\ell})\in U .
\end{equation}
\end{enumerate}
A least constructible profile table on this tower exists exactly when
these conditions hold for every $A$. It is then the table
$\Lambda_m=\bigcup_{d\mid m}\MI(c_d)$. Even when the test fails, one can
attain this lower bound simultaneously through any prescribed finite degree.
\end{theorem}
\begin{proof}
Membership in $U$ at a test degree in \eqref{eq:probe} is decided
by enumerating its divisors and using the input tables.

\emph{Equivalence of (1) and (2).}
Suppose $U$ is constructible and take an eventual gcd modulus $L'$
as in Lemma~\ref{lem:spectra}. A hole $m$ must be divisible by some
$t\in T$, since a divisor from $S$ already implies membership in $U$.
Choose $a$ arbitrarily large and coprime to $LL'$. Then $ta>M$ and
$\gcd(ta,L)=t$, so $ma\in U$. But $\gcd(ma,L')=\gcd(m,L')$.
Consequently no hole lies beyond the cutoff for $U$. Conversely, if
there are only finitely many holes, $U$ is upward closed and differs
from the finite union $V$ only by those deletions. Apply
Lemma~\ref{lem:spectra}.

\emph{Equivalence of (2) and (3).}
If a probe $n=\lcm(t,\ell^{b_\ell})$ is a hole, so is $n\ell^j$ for
every $j\ge0$. Indeed any witnessing divisor $d$ of $n\ell^j$ not already
dividing $n$ has $\ell$-valuation larger than $b_\ell$. Truncate that
valuation to $b_\ell$. The resulting divisor of $n$ still exceeds $M$
and has the same gcd with $L$, so would witness $n\in U$. This proves
necessity of \eqref{eq:probe}.

Conversely let $m$ be a hole and $t\in T$ divide $m$. Under
\eqref{eq:probe}, every $\ell\mid L$ has $v_\ell(m)<b_\ell$, by upward
closure of $U$. The largest divisor $a$ of $m$ coprime to $L$ is at most
$M$, since otherwise $ta$ would be a divisor greater than $M$ of gcd
$t$ with $L$. Hence
\[
                  m\le M\prod_{\ell\mid L}\ell^{b_\ell-1}.
\]
This also proves sufficiency when $L=1$ with the empty product.

\emph{Attaining every finite prefix.}
First note that if $m>M$ and $m\in V$
then $A$ is closed at $m$. This is immediate for a divisor from $S$.
For $t\in T$ dividing $m$, take $a$ large and coprime to $L$. The
profile is closed at $ta$ and hence at $ma$. Since $c_{ma}=c_m$, it is
closed at $m$. For any cutoff $C\ge M$ set
\[
                  U_C=U\cup\{m>C:m\in V\}.
\]
This is upward closed and eventually equal to $V$, so it is constructible.
Applying this construction to all $A$ and taking a labelled disjoint union
gives the required closures by Lemma~\ref{lem:interval}, and the profiles
are exactly $\Lambda_m$ for $m\le C$. Any least table must therefore
equal $\Lambda$ everywhere. It is attainable exactly when all its supports
are constructible, again by disjoint union.
\end{proof}

\begin{example}[Infinitely many missing powers]\label{ex:holes}
On $\F_2$ take an affine line with both rational points deleted, labelled
$\varnothing$, and two copies of $\Spec\F_4$, labelled $\{a\}$ and $\{b\}$.
Write $E=\{a,b\}$. At $m=1$ the only closed set is $E$. For odd $m>1$
the closed sets are $\varnothing,E$, and for even $m$ every subset is
closed. The empty profile is meet-irreducible exactly at odd $m>1$.
Its lower-bound support is therefore the set of positive integers
having an odd divisor greater than one. Here $M=1,L=2,T=\{1\}$ and the
probe $2$ fails. The holes are precisely the powers of two, including $1$.
Every finite prefix of the lower bound is attainable, but there is no
least constructible table. Adding one rational point labelled $E$ to the
example gives nonempty fibres without changing the closures.
\end{example}

\Needspace{16\baselineskip}
\subsection{Compatibility between different characteristics}

At good primes the lower bound \eqref{eq:envelope} only sees the powers
along the tower of the particular prime. The table \eqref{eq:req} sees
\emph{all} cyclic overgroups. The distinction is essential, because a
single constructible system must work across characteristics.

\begin{theorem}[Least table on all finite fields]\label{thm:globalleast}
Fix a constructibly realizable family and any description as in
Theorem~\ref{thm:allfields}(3).
The following two conditions together are necessary and sufficient
for a least constructible profile table.
\begin{enumerate}
\item For cyclic classes $u\le v$ in $\Cyc(G)$ one has
\begin{equation}\label{eq:nest}
                  \MI(\Phi(v))\subseteq\MI(\Phi(u)).
\end{equation}
\item At every $p\in B$ the tests \eqref{eq:probe} hold for every profile.
\end{enumerate}
When the least table exists it is \eqref{eq:envelope}. If it does not
exist, there is no inclusion-minimal constructible table either. The
same alternative holds on a fixed tower.
\end{theorem}
\begin{proof}
We first identify the only possible least table.
For any particular $(p,m)$ replace just the fibre at $p$ of a realization
by the construction of Theorem~\ref{thm:holes} through degree $m$.
This is done by restricting the old scheme to $\Z[1/p]$ and adjoining the
new vertical scheme over $\F_p$. Every other characteristic is unchanged.
The same procedure works for a finite list of fields. Thus any least
table is $\Lambda$, and the exceptional tests are necessary.

Suppose now that a constructible realization of $\Lambda$ exists. Its exact
profiles have an arithmetic description by Proposition~\ref{prop:ax}.
Take the compositum of its field with $L$, write $\Gamma$ for the resulting
Galois group and $\pi:\Gamma\to G$ for restriction. At degree one
$\Lambda_{p,1}=\MI(c_{p,1})$. By Chebotarev, every $g\in\Gamma$ occurs
up to conjugacy outside both finite exceptional sets, so the profile table
on the common group at $[\langle g\rangle]$ equals
$\MI(\Phi([\langle\pi(g)\rangle]))$. This identity also holds at every
power $g^j$. Extension of points gives inclusion from the table at $g$
to the one at $g^j$. Lifting a generator of a representative of $v$ and
choosing $j$ to reach a representative of $u$ proves \eqref{eq:nest}.

Conversely, under \eqref{eq:nest}, the meet-irreducibles themselves
give a reverse-nested profile table on $\Cyc(G)$. Realize it by the
finite \et{} construction of Theorem~\ref{thm:allfields}. At every
$p\notin B$ it coincides with $\Lambda_{p,m}$ because all earlier
divisor contributions are already included at $m$. On each remaining
tower apply Theorem~\ref{thm:holes} exactly.

Finally, intersect two tables for the same closures. In the fibre product
retain the constructible locus where all labels agree, partitioned into
finitely many disjoint locally closed pieces. With the common labels it
realizes the intersection, which still contains all proper meet-irreducibles.
A minimal table must equal its intersection with every other table, making
it least. This argument works over either base.
\end{proof}

\begin{corollary}[Comparing the two minima]\label{cor:comparison}
Write $u_0=[1]$ for the trivial subgroup class.
It suffices to check \eqref{eq:nest} for $u=u_0$.
If a least constructible table exists on all finite fields, then
$d=d_{\can}$ for the generic problem.
\end{corollary}
\begin{proof}
If $A$ is meet-irreducible at $u_0$, it is meet-irreducible wherever
it is closed. Indeed, any decomposition into two strictly larger closed
sets would also be a decomposition at $u_0$, since
$\Fix(\Phi(u))\subseteq\Fix(\Phi(u_0))$. Now suppose that the inclusions
at $u_0$ hold. For $u\le v$, each $A\in\MI(\Phi(v))$ is closed at $u$
and meet-irreducible at $u_0$, so is meet-irreducible at $u$.
This proves the first assertion.

For the second, use the description on the least controlling field.
Theorem~\ref{thm:globalleast} gives the inclusions at $u_0$.
If $R_A\ne\varnothing$, then $A$ is meet-irreducible at $u_0$ and
hence at every class in $D_A$. Thus $R_A=D_A$. When $R_A=\varnothing$
both costs are zero. Sum in \eqref{eq:cost}.
\end{proof}

\Needspace{21\baselineskip}
\section{Cyclic codes as a test case}\label{sec:code}

Let $\ell$ be an odd prime and $1\le k\le\ell-1$. Use the Grassmannian
of $k$-planes in $K^\ell$. The two predicates $P$ and $Q$ from the
introduction are rank conditions, hence constructible. Write
$\zeta_\ell$ for a primitive $\ell$th root of unity in $\overline\Q$ and
identify $\Gal(\Q(\zeta_\ell)/\Q)$ with $(\Z/\ell\Z)^\times$.

\begin{proposition}\label{prop:codes}
For $K=\F_q$ with $\ell\nmid q$, put $s=\ord_\ell(q)$. Then
\begin{align*}
 \text{a cyclic code omitting the all-one vector exists}
     &\quad\Longleftrightarrow\quad s\mid k,\\
 \text{a cyclic code containing the all-one vector exists}
     &\quad\Longleftrightarrow\quad s\mid(k-1).
\end{align*}
The least control field for the closure is $\Q(\zeta_\ell)^{H_k}$,
where $H_j=\{u\in(\Z/\ell\Z)^\times:u^j=1\}$. The least field for
the exact profiles of the two predicates on the Grassmannian is $\Q(\zeta_\ell)$.
For $2\le k\le\ell-2$ the closure family has no inclusion-minimal
constructible profile realization on all finite fields.
\end{proposition}
\begin{proof}
We use the standard description of cyclic codes \cite[Ch.~4]{HP}. Over the algebraic closure the cyclic shift has distinct eigenvalues
indexed by residues modulo $\ell$. An invariant subspace is a sum of
eigenlines. It descends precisely for a union of Frobenius orbits,
given by multiplication by $q$ on the indices. The zero index supplies
the all-one vector. Every other orbit has length $s$. This proves both
criteria, including $k=1$.

The first $k$ coordinate vectors span a space satisfying neither label.
For $k=1$, $Q$ forces $P$. For $k\ge2$ the span of the all-one vector
and the first $k-1$ coordinate vectors satisfies only $Q$, since it
omits the $k$th coordinate vector. Thus $P\Rightarrow Q$ is the only
nontrivial positive rule whose status can vary. It fails exactly on
$H_k$, with right translation stabilizer $H_k$. The exact profiles
also detect membership in $H_{k-1}$, and the two subgroups have
trivial intersection. Apply Proposition~\ref{prop:least}.

For $2\le k\le\ell-2$, at the class of the full cyclotomic group the
closed sets are $\varnothing,\{Q\},E$. At the trivial subgroup all
four subsets are closed. The empty profile is meet-irreducible at the
former and reducible at the latter, contradicting \eqref{eq:nest}.
\end{proof}

In the omitted characteristic $\ell$, the shift has minimal polynomial
$(X-1)^\ell$ since a coordinate vector is cyclic. The single Jordan block
has one invariant subspace in each dimension, containing the all-one vector.
This specifies the exceptional tower.

For $\ell=7$, $k=3$ and $7\nmid q$, the profiles $\varnothing$ and $\{Q\}$
always occur. The table gives the other two profiles and the implication.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$q\bmod 7$ & $\ord_7(q)$ & $P$ alone & Both labels & $P\Rightarrow Q$\\
\midrule
$1$   & 1 & yes & yes & false\\
$2,4$ & 3 & yes & no  & false\\
$6$   & 2 & no  & yes & true\\
$3,5$ & 6 & no  & no  & true\\
\bottomrule
\end{tabular}
\end{center}
The closure distinguishes two pairs of rows, so its least control field
has degree $6/3=2$. The profiles distinguish all four rows and require
degree $6$. The last two rows give the cases in the introduction.

\paragraph{Equal degrees without a least table.}
For the closures the least group is $C_2$, with the first two rows
corresponding to the trivial subgroup. Both $\varnothing$ and $\{Q\}$
are required on the whole group poset. Only the trivial subgroup
requires or allows $\{P\}$. The full profile is never required.
Each universally required profile costs one point and $\{P\}$ costs two.
Thus $d=d_{\can}=4$ by \eqref{eq:cost}, although
Proposition~\ref{prop:codes} rules out a least constructible table.
This disproves the converse of Corollary~\ref{cor:comparison}.

For a concrete comparison, $\F_2$ and $\F_9$ both belong to the second
row. The lower bounds from \eqref{eq:envelope} are
\[
 \Lambda_{2,1}=\bigl\{\{P\},\{Q\}\bigr\},\qquad
 \Lambda_{3,2}=\bigl\{\varnothing,\{P\},\{Q\}\bigr\}.
\]
The extra empty profile is already forced over $\F_3$. This pair
illustrates how the lower bound remembers subfields. The obstruction
across all primes follows from \eqref{eq:nest}, since a construction
can be changed at any finite set of primes.

\clearpage
\pdfbookmark[1]{Funding}{funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\pdfbookmark[1]{AI use declaration}{aiuse}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\pdfbookmark[1]{References}{bibliography}


\begin{thebibliography}{99}
\small

\bibitem{Ax}
J. Ax, The elementary theory of finite fields,
\emph{Ann. of Math.} (2) \textbf{88} (1968), 239--271.
\href{https://people.maths.ox.ac.uk/bays/mtpsf/Ax68.pdf}{Full text}.

\bibitem{Dov}
O. Dovgoshey, Isotone extensions and complete lattices,
\emph{J. Math. Sci.} \textbf{246} (2020), 631--647.
\href{https://doi.org/10.1007/s10958-020-04769-2}{DOI}.

\bibitem{Franchi}
C. Franchi, On minimal degrees of permutation representations of
abelian quotients of finite groups,
\emph{Bull. Aust. Math. Soc.} \textbf{84} (2011), 408--413.
\href{https://doi.org/10.1017/S000497271100267X}{DOI}.

\bibitem{Fried}
M. D. Fried, The place of exceptional covers among all diophantine
relations, \emph{Finite Fields Appl.} \textbf{11} (2005), 367--433.
\href{https://doi.org/10.1016/j.ffa.2005.06.005}{DOI}.

\bibitem{FHJ}
M. D. Fried, D. Haran and M. Jarden, Effective counting of the points
of definable sets over finite fields, \emph{Israel J. Math.}
\textbf{85} (1994), 103--133.
\href{https://www.math.uci.edu/~mfried/paplist-ff/FrJHarEffCountPts1994.pdf}{Full text}.

\bibitem{FS}
M. D. Fried and G. Sacerdote, Solving diophantine problems over all residue
class fields of a number field and all finite fields,
\emph{Ann. of Math.} (2) \textbf{104} (1976), 203--233.
\href{https://doi.org/10.2307/1971045}{DOI}.

\bibitem{FHS}
M. Fusari, S. Harper and P. Spiga, Kronecker classes, normal coverings
and chief factors of groups,
\emph{Bull. Aust. Math. Soc.} \textbf{113} (2026), 108--115.
\href{https://doi.org/10.1017/S0004972725000176}{DOI}.

\bibitem{Ganter}
B. Ganter, Random extents and random closure systems, in
\emph{Concept Lattices and Their Applications 2011},
CEUR Workshop Proceedings \textbf{959}, 309--318.
\href{https://ceur-ws.org/Vol-959/paper21.pdf}{Full text}.

\bibitem{GO}
B. Ganter and S. Obiedkov, Implications in triadic formal contexts,
in \emph{Conceptual Structures at Work}, Lecture Notes in Comput. Sci.
\textbf{3127}, Springer, 2004, 186--195.
\href{https://doi.org/10.1007/978-3-540-27769-9_12}{DOI}.

\bibitem{GW}
B. Ganter and R. Wille, \emph{Formal Concept Analysis: Mathematical
Foundations}, Springer, Berlin, 1999.
\href{https://doi.org/10.1007/978-3-642-59830-2}{DOI}.

\bibitem{HP}
W. C. Huffman and V. Pless, \emph{Fundamentals of Error-Correcting Codes},
Cambridge University Press, Cambridge, 2003,
\href{https://www.cambridge.org/core/books/abs/fundamentals-of-errorcorrecting-codes/cyclic-codes/6ACE30F4711C2B506364A517837EBC63}{Ch.~4}, 121--167.

\bibitem{Jar}
O. J\"arviniemi, Solvability of a system of polynomial equations modulo
primes, \emph{Bull. Aust. Math. Soc.} \textbf{106} (2022), 404--407.
\href{https://doi.org/10.1017/S0004972722000260}{DOI}.

\bibitem{Jehne}
W. Jehne, Kronecker classes of algebraic number fields,
\emph{J. Number Theory} \textbf{9} (1977), 279--320.
\href{https://doi.org/10.1016/0022-314X(77)90066-X}{DOI}.

\bibitem{KKS}
H. Kautz, M. Kearns and B. Selman, Horn approximations of empirical data,
\emph{Artificial Intelligence} \textbf{74} (1995), 129--145.
\href{https://doi.org/10.1016/0004-3702(94)00072-9}{DOI}.

\bibitem{LW}
S. Lang and A. Weil, Number of points of varieties in finite fields,
\emph{Amer. J. Math.} \textbf{76} (1954), 819--827.

\bibitem{Praeger}
C. E. Praeger, Kronecker classes of fields and covering subgroups of
finite groups, \emph{J. Austral. Math. Soc. Ser. A} \textbf{57} (1994),
17--34. \href{https://doi.org/10.1017/S1446788700036028}{DOI}.

\bibitem{Serre}
J.-P. Serre, \emph{Lectures on $N_X(p)$}, A K Peters/CRC Press, 2012.
Numbering follows the
\href{https://www.college-de-france.fr/media/jean-pierre-serre/UPL9140953003901187132_14___Lectures_on_N_X.pdf}{author's text of 28 April 2014}, Chapter~3.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/04JI}{Tag 04JI},
Schemes \et{} over a point.

\bibitem{vdD}
L. van den Dries, A remark on Ax's theorem on solvability modulo primes,
\emph{Math. Z.} \textbf{208} (1991), 65--70.
\href{https://doi.org/10.1007/BF02571510}{DOI}.
\end{thebibliography}
\end{document}